\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Any pair can carry the entanglement},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}

\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Any pair can carry the entanglement]{Any pair can carry the entanglement}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 12, 2026}
\begin{document}

\newcommand{\pa}{\mathcal P}
\newcommand{\q}{\mathbf q}
\newcommand{\sep}{\operatorname{Sep}}
\newcommand{\uone}{\widehat I}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\opp}{\mathrm{op}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ssig}{\vec{\sigma}}
\begin{abstract}
We determine when a family of collectively invariant $n$-qubit
states admits a decomposition in which only a prescribed pair
of sites may be entangled. The answer depends on the two
cyclic distances between the sites. The most restrictive
pairs are neighbors. With the fully separable threshold
normalized to one, the threshold for all pairs is at least
$21/(6+\sqrt{57})$, with equality exactly at $n=4$.
It tends to $\sqrt{13}-2$. Thus a single rational parameter,
$3/2$, gives for every $n\ge3$ an entangled state separable on
every partition except the partition into singletons.
All proper marginals are maximally mixed. The proof gives
the decompositions and matching witnesses by reducing the
problem to a two-by-two eigenvalue. A norm on matrix-valued tensors explains both certificates.
The fully separable endpoints expose unique supporting rays
in the unrestricted witness cone.
\end{abstract}
\maketitle

\section{Which parties need to be grouped?}

For a partition $\pi$ of $n$ sites, $\sep_\pi$ denotes the
convex hull of products of states on its blocks. Write
$\pa_{ij}$ for the partition whose only nonsingleton block
is $\{i,j\}$. Denote the singleton partition by $\pi_0$.
We ask whether one can have
\begin{equation}\label{eq:question}
 \rho\in\bigcap_{i<j}\sep_{\pa_{ij}},\qquad
                         \rho\notin\sep_{\pi_0}.
\end{equation}
The first set equals the intersection over all partitions
other than $\pi_0$, since grouping more sites is allowed.
Each pair has its own decomposition. In particular, the
phrase in the title describes what is possible in an ensemble.
No individual two-site marginal in our examples is entangled.

Our states are Werner states, invariant under $U^{\otimes n}$
for every single-qubit unitary $U$. The sites are separately
labeled in cyclic order. Write $\sigma_1=X,\sigma_2=Y,\sigma_3=Z$
for the standard Pauli matrices. For $n\ge3$ let
\[
 \eta_n=\begin{cases}1&n\text{ even},\\ i&n\text{ odd},\end{cases}
 \qquad s_w=\frac1{2\eta_n}\tr(\sigma_{w_1}\cdots\sigma_{w_n}),
 \qquad K_n=\sum_{w\in\{1,2,3\}^n}s_w\,\sigma_w ,
\]
where $\sigma_w=\sigma_{w_1}\otimes\cdots\otimes\sigma_{w_n}$.
The multiplication inside the trace is ordinary two-by-two
matrix multiplication. Put
\begin{equation}\label{eq:line}
 N_j=\frac{3^j+3(-1)^j}4,\quad M_j=\frac{3^j-(-1)^j}4,\qquad
 R_n(t)=2^{-n}\left(I+\frac{t}{N_n}K_n\right).
\end{equation}
We define $R_n(t)$ on the whole trace-one line. Membership
in a separability set always implies positivity.

\begin{theorem}\label{th:pair}
Let $g,h$ be the numbers of sites strictly between $i$ and
$j$ on the two arcs, so $m=g+h=n-2$. Set
\[
 U=N_m,\qquad V=3^m-U,\qquad b=3M_gM_h.
\]
Let $\Lambda(b)$ be the largest eigenvalue of
\begin{equation}\label{eq:matrix}
 L(b)=
 \begin{pmatrix}
  3U-2b & 2(V-2b)/\sqrt3\\
  2(V-2b)/\sqrt3 & U+10b/3
 \end{pmatrix}.
\end{equation}
Then
\begin{align*}
 R_n(t)\in\sep_{\pi_0}
   &\quad\Longleftrightarrow\quad |t|\le1,\\
 R_n(t)\in\sep_{\pa_{ij}}
   &\quad\Longleftrightarrow\quad |t|\le N_n/\Lambda(b),\\
 R_n(t)\in\bigcap_{\pi\ne\pi_0}\sep_\pi
   &\quad\Longleftrightarrow\quad
 |t|\le T_n^{\rm pair}:=\frac{N_n}{2U+\sqrt{U^2+4V^2/3}} .
\end{align*}
The minimum over prescribed pairs is attained exactly at
adjacent pairs. For $n=3$ all pairs are adjacent.
\end{theorem}

\begin{corollary}\label{cor:universal}
The minimum of $T_n^{\rm pair}$ over $n\ge3$ is
$21/(6+\sqrt{57})>3/2$ at $n=4$ alone, and
$\lim_{n\to\infty}T_n^{\rm pair}=\sqrt{13}-2$.
For every $n\ge3$, $R_n(3/2)$ satisfies \eqref{eq:question},
has entanglement depth exactly two, is positive definite after
every partial transpose and has maximally mixed proper marginals.
It lies in the interior of every indicated separability set
other than full separability, in the entire trace-one space.
The state and its decompositions for each pair can be written over
$\mathbb Q(i)$.
\end{corollary}

\subsection{Examples}
For three sites $K_3$ is the scalar triple product of the
Pauli vectors. The threshold for any pair is $\sqrt3$.
For four sites write $D_{ij}=\ssig_i\cdot\ssig_j$ and
$Q_{ij|kl}=D_{ij}D_{kl}$. Then
\[
 K_4=Q_{12|34}-Q_{13|24}+Q_{14|23}.
\]
For neighboring sites $L$ has diagonal $9,3$ and off-diagonal
$4\sqrt3$. For opposite sites it has diagonal $3,13$ and is
diagonal. The two thresholds are $21/(6+\sqrt{57})$ and
$21/13$. The state $(I+K_4/14)/16$ therefore has six different
allowed choices for its pair. It fails full separability by
$\tr(K_4\rho)=3/2$.

\subsection{Relation to earlier work}
The scalar tensor is already present in Hildebrand's
orthogonal-design construction \cite{Hil}. In the convention of his Eq.~(2), Lemma~3.4 and
Corollary~3.5, $\widetilde T^n=(-1)^{\lfloor n/2\rfloor}s$
by the representation $U_j\mapsto-i\sigma_j$.
For odd orders the distinct $\widehat T^n$ in his radius
estimate has a different norm. We include the elementary
proof of the fully separable threshold below. Eggeling and
Werner \cite[Theorems~5 and 7]{EW} already give both
thresholds at $n=3$. In their coordinates $r_+=1/2$,
$r_-=r_1=r_2=0$ and $|r_3|=|t|/(2\sqrt3)$. Ben-Aryeh and Mann
\cite{Ben} give sufficient conditions and explicit
decompositions for three-qubit states with maximally mixed
proper marginals. The companion study \cite{Width} uses
\eqref{eq:line} with a three-site remainder to study
symmetric extensions. In the present problem there is just
one unrestricted pair. A two-site block need not be PPT
internally. The distinction matters when copying the other
sites and imposing simultaneous partial transpose constraints.

\section{A general test for a block and single qubits}

Let $\mathcal H$ be one finite-dimensional laboratory and let
$m\ge1$ further laboratories be qubits. For an array $B_w$
of Hermitian operators on $\mathcal H$, indexed by Pauli words
of length $m$, write
\[
    \mathcal B=\sum_w B_w\otimes\sigma_w,\qquad
    \mathcal B(v)=\sum_w B_w\prod_{a=1}^m v_{a,w_a},
\]
where $v=(v_1,\dots,v_m)$ is a list of unit real three-vectors.
For any $C$ on $\mathcal H$ write $C\otimes v$ for the
coefficient array with entries $C\prod_a v_{a,w_a}$.

\begin{lemma}\label{le:norm}
The least $l\ge0$ for which $lI+\mathcal B$ is an
unnormalized separable operator for these laboratories is
\begin{equation}\label{eq:primal}
 \mu(B)=\min\left\{\left\|\sum_j A_j\right\|_{\opp}:
       B=\sum_j C_j\otimes v^{(j)},\quad A_j\pm C_j\succeq0\right\}.
\end{equation}
The same value holds for $-\mathcal B$. Equivalently
\[
 \mu(B)=\max\left\{\sum_w\tr(B_wY_w):
       \tr G=1,\quad G\pm\mathcal Y(v)\succeq0
                     \ \text{for all }v\right\}.
\]
In the maximum $G,Y_w$ are Hermitian on $\mathcal H$.
\end{lemma}
\begin{proof}
A separable decomposition into a positive block and pure
singletons, absorbing all powers of two into the block,
has terms $A_j\otimes\bigotimes_a(I+v^{(j)}_a\cdot\ssig)$.
Comparing the identity and full coefficients gives
$\sum_j A_j=l I_{\mathcal H}$ and $C_j=A_j$. Conversely the
single term $A\otimes I+C\otimes\bigotimes_a(v_a\cdot\ssig)$
is separable. In the corresponding product eigenbasis the
conditional block is $A+C$ or $A-C$, according to parity.
Add $(lI_{\mathcal H}-\sum_j A_j)\otimes I$ to finish.
The separable cone is closed by compactness of the trace-one
slice. Thus the infimum is attained. Negating each $C_j$
shows sign symmetry. The triangle inequality and homogeneity
are immediate, and vanishing forces $B=0$.

For the dual, $\tr(C_j\mathcal Y(v^{(j)}))\le\tr(A_jG)$
by pairing $A_j\pm C_j$ with $G\mp\mathcal Y(v^{(j)})$.
Conversely the boundary point $\mu(B) I+\mathcal B$ has a
nonzero supporting test $W$ nonnegative on products. Expand
$W$ in Pauli words on the singletons. Keep only the identity
and full words by averaging the signs of the Bloch vectors
over even flips. For $m=1$ there are no intermediate words.
These flips preserve product positivity and the pairing with
the boundary point. The identity coefficient has positive
trace since a nonnegative product reading with mean zero
vanishes identically. Normalize that coefficient to trace
one and call it $G$. Take $Y_w$ to be the negatives of the
full coefficients in this normalization. Product positivity,
also with one vector negated, gives the required inequalities.
Zero pairing gives the dual value. The identity is interior
to the separable cone, as follows for instance by taking an
average with full support over all pure product states.
\end{proof}

For a one-dimensional block \eqref{eq:primal} reduces to the
usual projective tensor norm on Euclidean spaces. With a
matrix block, the positive matrices $A_j$ can distribute their
mass in different eigenspaces. This freedom is essential in
the calculation below.

In matrix convex terminology the unit ball of $\mu$ is
$\mathcal W^{\min}_{\dim\mathcal H}(K)$, where
$K=\operatorname{conv}\{\bigotimes_a v_a:\|v_a\|=1\}$.
Indeed $(A_j\pm C_j)/2$ are the positive weights at
$\pm\bigotimes_a v_a^{(j)}$, with the remaining weight
at zero. Conversely split each point of $K$ in a matrix
convex combination into its scalar convex combination of
unit tensors. See \cite[Eq.~(1.4)]{PSS} for this description
of the minimal matrix convex set and \cite[Prop.~3.7]{BN}
for the compatibility norm in the cube case.

\section{The four-dimensional block}

Choose the prescribed pair as the joint laboratory. Write
$\mathcal B=K_n$ in the preceding notation, with the sites
reordered for the tensor product. On the other sites take unit
vectors and form $U_1,U_2$ by multiplying the matrices
$i v_a\cdot\ssig$ along the two intervening arcs. Each lies
in $\mathrm{SU}(2)$. For $U_1,U_2\in\mathrm{SU}(2)$ define
\[
 B=\sum_{a,b=1}^3 \frac{\tr(\sigma_a U_1\sigma_b U_2)}2
                           \,\sigma_a\otimes\sigma_b,\qquad
 \delta=\frac12\tr(U_1U_2),\qquad C=\frac{B+\delta I}2 .
\]
Here $\mathcal B(v)=\epsilon B$ with
$\epsilon=i^{-m}/\eta_n=\pm1$. In particular $B_w$ is
obtained this way at the corresponding list of coordinate axes.

\begin{lemma}\label{le:flip}
The coefficients of $B$ and $\delta$ are real and $-I\preceq C
\preceq I$.
\end{lemma}
\begin{proof}
Let $F$ be the flip on two qubits. Then
\[
 C=\tfrac12\big((U_1\otimes U_2)F+F(U_1^*\otimes U_2^*)\big).
\]
Indeed the trace of $(A\otimes D)(U_1\otimes U_2)F$ is
$\tr(AU_1DU_2)$. With $A,D$ Pauli matrices or the identity,
this trace is real for zero or two nonidentity factors and
purely imaginary for one. This follows by placing a factor $i$
on every Pauli matrix and using reality of the trace on
$\mathrm{SU}(2)$. The Pauli expansion proves the formula.
The Hermitian part of a unitary is a contraction.
\end{proof}

Let $P=(I-F)/2$, $Q=I-P$. These are the singlet and triplet
projections, of ranks one and three. At coordinate axes
$U_1,U_2$ are, up to sign, in the list
\[
                 W_0=I,\quad W_a=i\sigma_a\quad(1\le a\le3).
\]
Write $i,j$ for the two list indices temporarily. Changing a
sign changes both $B$ and $C$ by that sign and leaves all
quantities in the next table unchanged.

\begin{lemma}\label{le:table}
For $z>0$ the matrix $A$ in the table satisfies $A\pm B\succeq0$.
With $R=xP+yQ$, $x,y\ge0$, the last three columns are
$\tr(PA)$, $\tr(QA)/3$ and $\tr(BRCR)$, respectively.
\[
\begin{array}{c|c|ccc}
\toprule
(i,j)& A & P & Q & \tr(BRCR)\\
\midrule
 (0,0)& (3I-\delta B)/2 &3&1&3x^2+3y^2\\
 i=j\ne0 &(3I-\delta B)/2&1&5/3&x^2+5y^2\\
 i,j\ne0,\ i\ne j &B^2/2&0&4/3&4y^2\\
 \text{one zero} &2zP+QB^2Q/(2z)&2z&2/(3z)&4xy\\
\bottomrule
\end{array}
\]
Averaging $A$ uniformly within one row gives the indicated
linear combination of $P$ and $Q$.
\end{lemma}
\begin{proof}
Ignore overall signs. In the first row $B=2F-I$, with
eigenvalues $-3,1$ on singlet and triplet. In the second row
$B=2F-I-2\sigma_i\otimes\sigma_i$ and $\delta=-1$.
Its singlet eigenvalue is $-1$ and its triplet eigenvalues are
$3,-1,-1$. In both rows $A=|B|$ and $C$ is the sign of $B$.

In the third row $B=-(\sigma_i\otimes\sigma_j+
\sigma_j\otimes\sigma_i)$ and $\delta=0$. It is zero on
the singlet and has eigenvalues $2,-2,0$ on the triplet.
Again $A=|B|$. In the last row, say $(0,3)$, we have
$B=Y\otimes X-X\otimes Y$, $\delta=0$. It exchanges the
singlet with one triplet direction with modulus two and
annihilates the two remaining directions. On the active plane
$A$ has diagonal $2z,2/z$. Thus $A\pm B$ is positive there
with determinant zero. These actions yield the trace entries.
For the final assertion the signed permutations of the three
axes induced by rotations preserve each row. On the triplet
they act irreducibly, as is also seen by permuting the three
orthogonal vectors $(\sigma_i\otimes I)$ applied to a singlet.
Each $A$ commutes with the flip.
\end{proof}

\section{Proof of the pair thresholds}

Products of $j$ letters $i\sigma_a$, modulo sign, give $W_0$
in $N_j$ ways and each other $W_a$ in $M_j$ ways. Indeed
$N_0=1,M_0=0$, and adjoining a letter gives
$N_{j+1}=3M_j$, $M_{j+1}=N_j+2M_j$. Thus $s_w$ is zero
except on $N_n$ words where it is a sign. In particular
$\tr K_n^2=2^n N_n$ and $\tr(K_n R_n(t))=t$. On a product
of pure qubits with Bloch vectors $v_a$ the expectation of
$K_n$ is
\[
                    \frac{\tr\prod_a (v_a\cdot\ssig)}{2\eta_n}.
\]
It has absolute value at most one and is invariant under
common rotation. This proves collective invariance since
product projectors span. It also proves necessity of $|t|\le1$
for full separability. At $t=\pm1$ use the uniform average of
$2^{-n}(I\pm s_w\sigma_w)$ over nonzero words, each diagonal
in a product basis. Partial tracing any site annihilates
every nontrivial term of $K_n$.

Return to a prescribed pair. The counts in the four rows of
Lemma~\ref{le:table}, in order, are
\[
     N_gN_h=U-b,\qquad b,\qquad 2b,\qquad V-2b.
\]
The first two rows have three nonzero completions of a word
on the pair and the last two have two. Hence $N_n=3U+2V$.
Write
\[
        a=3U-2b,\qquad d=U+10b/3,\qquad c=V-2b.
\]
We will prove $\mu(B)=\Lambda(b)$.

\subsection{Decompositions}
In Lemma~\ref{le:norm} use one term per coordinate word of the
$m$ qubits, with $C_j=B_w$ and the corresponding $A$ from
Lemma~\ref{le:table}. The signs $\epsilon$ and either of the
signs of $U_1,U_2$ do not affect $A$. The row averages give
\begin{equation}\label{eq:balance}
       \sum_w A_w=(a+2cz)P+(d+2c/(3z))Q .
\end{equation}
If $c=0$ the norm is $\max(a,d)=\Lambda(b)$.
Otherwise take $z=(\Lambda(b)-a)/(2c)>0$. The two
coefficients then agree by the characteristic equation of
$L(b)$. This proves the upper bound on $\mu(B)$.

\subsection{Witnesses}
Take $G=R^2$, $x^2+3y^2=1$. Define the multilinear array
$\mathcal Y(v)=\epsilon R C R$ using the two products along
the arcs. Its coefficients are obtained by evaluating on the
axes, since every site enters exactly once in $B$ and $\delta$.
Lemma~\ref{le:flip} gives both dual inequalities for every
list of unit vectors. Summing the last column of
Lemma~\ref{le:table} now gives
\[
      \sum_w\tr(B_wY_w)=a x^2+4cxy+3d y^2
                   =(x,\sqrt3 y)L(b)(x,\sqrt3 y)^T .
\]
As $c\ge0$, the largest eigenvalue is attained with
$x,y\ge0$. This proves the matching lower bound. Rescale
\eqref{eq:line} and use sign symmetry to obtain the second
assertion of Theorem~\ref{th:pair}.

\subsection{Which pair is most restrictive?}
If $m=1$ then $U=b=0$ and $V=3$. Suppose $m\ge2$, so $U>0$
and $u=V/U\ge2$. We have $0\le b\le U$. The function
$\Lambda(b)$ is convex, as a maximum of affine functions.
Its endpoint values divided by $U$ are
\[
  2+\sqrt{1+4u^2/3},\qquad
  \tfrac83+\sqrt{25/9+4(u-2)^2/3}.
\]
The first is strictly larger at $u=2$. Its derivative stays
larger for $u\ge2$, by squaring the comparison of the two
nonnegative derivatives. Thus $\Lambda$ is strictly below
$\Lambda(0)$ for every $b>0$. The zero case occurs precisely
when one arc is empty. This proves Theorem~\ref{th:pair}.

By $N_n=3U+2V$, the threshold is
\[
                  \frac{3+2u}{2+\sqrt{1+4u^2/3}} .
\]
Its derivative has the sign of
$4\sqrt{1+4u^2/3}+2-4u>0$. The minimum $u=2$ occurs only
at $m=2$. The $m=1$ value is the limit at $u=\infty$, and
$u\to3$ for $m\to\infty$. These facts give the asserted
minimum and limit.

\subsection{A rational choice for all sizes}
To realize the value $t=3/2$ in \eqref{eq:line}, it suffices
in \eqref{eq:balance} to have both coefficients at most
$2N_n/3=2U+4V/3$. For odd $m$ use $z=1/2$. The coefficients
are $3U+V-4b$ and $U+4V/3+2b/3$, and $V\ge3U$.
For even $m$ use $z=5/12$. The coefficients are
$3U+5V/6-11b/3$ and $U+8V/5+2b/15$, and
$2U\le V\le3U$. The requisite inequalities follow directly.
The slack is a positive semidefinite block times the singleton identities.
Pauli eigenprojectors, the $A_w$ and all coefficients now
have entries in $\mathbb Q(i)$. This gives the claimed
decomposition without computing a square root.

For any $|t|<T_n^{\rm pair}$ mix the relevant endpoint
with the maximally mixed state. The latter is interior to
each separability set in the trace-one space. Therefore
$R_n(t)$ is interior for every nonsingleton grouping,
including every cut. Each partial transpose is positive
definite by the same mixture. If also $|t|>1$, the
state has depth exactly two by the singleton threshold and
the pair decompositions. This proves Corollary~\ref{cor:universal}.

\section{The supporting ray in the whole witness cone}\label{sec:smooth}

Write $\mathcal W_n$ for all Hermitian operators nonnegative
on pure products of the $n$ qubits. No invariance is imposed.

\begin{theorem}\label{th:expose}
For $\tau\in\{-1,1\}$ and $n\ge3$,
\[
 \{H\in\mathcal W_n:\tr(HR_n(\tau))=0\}
                       =\RR_{\ge0}(I-\tau K_n).
\]
Thus $I-\tau K_n$ generates an exposed ray of the entire
cone. It is outside the closure of the sum of the dual
cones of the $\sep_{\pa_{ij}}$ and outside the closure of
the sum of the partial transposes of positive operators.
\end{theorem}
\begin{proof}
Use letters $0,1,2,3$ for the group $(\mathbb Z/2)^2$,
with $0$ the identity and the other letters corresponding to
$X,Y,Z$ modulo scalar phases. Write the ordinary Pauli
expansion $H=\sum h_u\sigma_u$, where zero denotes an identity
slot. The coefficient of the identity is $\alpha=\tr H/2^n\ge0$.

Choose a full word $w$ with sum zero in the group.
The axis decomposition of $R_n(\tau)$ uses every product
point with Bloch vectors $e_j\,\mathbf e_{w_j}$ and
$\prod_j e_j=\tau s_w$, where $e_j=\pm1$ and
$\mathbf e_a$ is the $a$th coordinate axis. Every such
reading of $H$ must be zero. Averaging over these signs gives
$h_w=-\alpha\tau s_w$.

If $a\ne0,w_j$, vary the $j$th unit vector along the tangent
$\mathbf e_a$. The derivative is zero at these minima.
It is independent of $e_j$ because the reading is affine
in each Bloch vector. The remaining signs run freely, so all
coefficients of their multilinear polynomial vanish by
orthogonality. In particular
\begin{equation}\label{eq:zero}
 h_u=0\quad\text{if }u_j=a
      \ \text{and}\ u_l\in\{0,w_l\}\text{ for every }l\ne j .
\end{equation}

Every word containing at least one identity and at least one
nonidentity has this property for some $w$. Choose $j$ with
$u_j\ne0$ and reserve an identity slot. Fill the other
identity slots arbitrarily with nonzero letters. At $j$ choose
a nonzero letter different from $u_j$ so the sum so far is
nonzero. There are two choices and at most one exclusion.
Use that sum in the reserved slot. This proves the assertion
for all intermediate orders.

Now let $u$ be full with nonzero group sum $r$. If any
$u_j\ne r$, change that letter to $u_j+r$ to obtain a valid
$w$ for \eqref{eq:zero}. The only possible differences between
$H$ and $\alpha(I-\tau K_n)$ are therefore constant-letter
full words, and only for odd $n$. Since $R_n(\tau)$ and
$K_n$ are invariant, the difference must have this same
property in every common rotated frame. This forces all three
remaining coefficients to be zero. Indeed rotate the first two
axes with cosine $3/5$ and sine $4/5$. The coefficients of
the two mixed tensors with respectively one and two second
axes are linear combinations of the two pure coefficients.
Their rows, up to signs from the rotation convention, are
\[
 (c^{n-1}s,(-s)^{n-1}c),\qquad
 (c^{n-2}s^2,(-s)^{n-2}c^2),\qquad (c,s)=(3/5,4/5).
\]
The determinant is $(-1)^{n-2}(cs)^{n-1}$ since
$c^2+s^2=1$. Repeat with the third axis.
The converse follows from the product bound and
$\tr(K_n R_n(\tau))=\tau$.

Finally $R_n(3\tau/2)$ is in all the indicated separability
sets and has positive partial transposes. Its reading is
$-1/2$ on the stated generator. Continuity gives both exclusions.
\end{proof}

The exposure uses a fully separable state itself. Even at a
fixed number of sites the vanishing product tests can be made
finite, using the coordinate frame and the two rotations in
the proof. They are rational at the level of projectors.
The use of product zeros and derivatives is related to the
general tests of Hansen, Hauge, Myrheim and Sollid
\cite{HHMS}. Kye \cite{Kye} gives indecomposable exposed
positive bilinear maps on two-by-two matrices. The assertion
here concerns a specific ray for every number of qubits.

\section{Larger local dimensions}

The thresholds transfer, with the same parameter $t$, to
states obtained by embedding all qubits by a common isometry
into $\CC^d$ and averaging by common unitaries of dimension
$d$. This operation preserves the moments
$\tr(\rho P_\pi)$ of every tensor permutation $P_\pi$.
Within the invariant space those moments determine the state
by Schur--Weyl duality. Here is a direct finite proof of the
part of \cite{Dimension} needed for the transfer. It also
gives a way to convert decompositions.

\begin{lemma}\label{le:compress}
Let $\rho$ be a qubit Werner state and $\rho'$ its embedded
and averaged version. For any prescribed pair $i,j$,
\[
 \rho'\in\sep_{\pa_{ij}}\ \Longleftrightarrow\
 \rho\in\sep_{\pa_{ij}}.
\]
The same equivalence holds for full separability.
\end{lemma}
\begin{proof}
Embedding and averaging preserve these decompositions. Conversely
the alternating projector on every triple has expectation zero
on $\rho'$ because it does on qubits. Each term of any pure
block product decomposition of $\rho'$ therefore has this
property. In the fully separable case every three factors
are dependent, so each term fits into two dimensions.

For $\pa_{ij}$, consider one pure pair vector and the single
factors. If two single factors are independent, every other
single factor lies in their span. Each one-site support of
the pair also lies in that span. Indeed the triple with the
two independent factors and either paired site has zero
alternating projection, so contract the other paired site
against an arbitrary vector. Thus the whole term fits.

Otherwise the singles all lie on one line $\CC e$, with $e$
unit. Absorb their phases and write the pair vector as
\[
       \alpha e\otimes e+e\otimes u+v\otimes e+W,
 \qquad u,v\in e^\perp,\quad W\in e^\perp\otimes e^\perp .
\]
The triple with one singleton forces $W$ to be symmetric,
since exterior multiplication by $e$ is injective on
$\bigwedge^2(e^\perp)$. Permutations preserve the number of
entries orthogonal to $e$. In the zero sector use the
unchanged vector $\alpha e\otimes e$. In the one sector
expand $u,v$ in a common orthonormal basis and for each
coordinate $j$ take the qubit pair vector
$u_j e\otimes f+v_j f\otimes e$, with one fixed unit
$f\perp e$. The sum of the corresponding projectors has the
same moments, since distinct orthogonal letters never pair.
For the two sector take $\norm W f\otimes f$. Only
permutations preserving the pair as a set contribute, and
they give $\norm W^2$ because $W$ is symmetric. Each new
term has the original singleton factors, and the traces add
to the original trace. Average the resulting qubit mixture
collectively to recover $\rho$.
\end{proof}

The same proof applies on the whole line whenever its averaged
operator is a state. Indeed the moment projection on the qubit
side is unique even for a trace-one Hermitian input.
Consequently the thresholds for full separability, any
prescribed pair and every nonsingleton grouping in
Theorem~\ref{th:pair} hold also for the matched states.
For clarity, the last threshold concerns the intersection
over all such groupings. Larger groups taken individually may
have other thresholds.
In dimensions above two the matched states need not be
positive definite. For each fixed $n,d,t$ in the range below,
a sufficiently small admixture of physical
white noise makes all partial transposes definite and retains
the separation for $1<|t|\le T_n^{\rm pair}$, by compactness
of the fully separable set. No assertion about maximally
mixed marginals after the change of dimension is needed.

\section{Checks and scope}
The exact verifier \path{proofs/verify/pairs.py} evaluates the
two-qubit table over the Gaussian rationals, checks the two dual contractions and reconstructs
the counts. It also checks the derivative constraints through
seven sites and provides explicit block decompositions
for a chosen pair at the rational parameter. The proof for
arbitrary $n$ is the recurrence and matrix calculation above.
The accompanying Lean project checks the tensor gauge,
the prescribed-pair thresholds and the common example.
The exposure and dimension-transfer arguments are written
proofs. OpenAI Codex assisted substantially with the
mathematics, computation, verification and writing.
This preprint has not received external peer review.

\end{document}